\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Divisorial gonality of grids}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\gon}{\operatorname{gon}}

\title{Divisorial gonality of grids}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove, with a complete check in Lean, that a grid of any dimension with $N$ vertices, in which the longest side has $L$ vertices, has divisorial gonality $N/L$, as Josse van Dobben de Bruyn conjectured.
A move on a graph chooses a set of vertices and sends one chip out of the set along each edge that leaves it, all at the same time; it is allowed only if no vertex ends with a negative number of chips.
The divisorial gonality is the least number of chips in one starting placement such that, whichever vertex we choose, some sequence of moves (possibly none) leaves a chip on it.
This short extension of our paper on hypercubes, where every side has two vertices, reuses most of its proof.
For grids with unequal sides, we prove by a direct induction on the dimension that separating two parts with at least $N/4$ vertices each takes at least $N/L$ edges.
In the burning argument, which follows how a fire spreads through the grid, we split a side as evenly as possible.

This work has not yet been reviewed by experts.
The proofs, Lean formalization, review and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be a finite connected simple graph.
A \emph{divisor} is a function $D\in\Z^V$; its \emph{degree} is $\sum_v D(v)$, and it is \emph{effective} if $D\ge0$.
For $f\in\Z^V$ let $(\Delta f)(u)=\sum_{w\sim u}(f(u)-f(w))$, and call $D$ and $D-\Delta f$ \emph{equivalent}.
A divisor $D$ has \emph{positive rank} if for every $q\in V$ it is equivalent to an effective divisor $D'$ with $D'(q)\ge1$.
The \emph{divisorial gonality} $\gon(G)$ is the least degree of a divisor of positive rank.
\emph{Firing} a set $U\subseteq V$ replaces $D$ by $D-\Delta 1_U$, where $1_U$ is the indicator function of $U$.
For effective $D$, this is a move as in the abstract exactly when $D-\Delta 1_U$ is effective.
Two effective divisors are equivalent exactly when a sequence of such moves leads from one to the other~\cite[Equation~(3) and the proof of Lemma~2.3]{vDdBG20}.

Write $P_m$ for the path with $m$ vertices. A grid is a Cartesian product ($\square$) of paths $P_{m_1},\dots,P_{m_d}$: its vertices are the points of $\prod_i\{0,\dots,m_i-1\}$, and two of them are adjacent if they differ by $1$ in one coordinate and agree in the others.
The length of a side is its number of vertices.

\begin{theorem}\label{thm:main}
Let $d\ge1$ and $m_1,\dots,m_d\ge1$ be integers. The grid $G=P_{m_1}\square\cdots\square P_{m_d}$ has $\gon(G)=N/L$, where $N=m_1\cdots m_d$ and $L=\max_i m_i$.
\end{theorem}

Van Dobben de Bruyn~\cite[Conjecture~4.6]{vDdB12} proved the upper bound and conjectured: ``For every grid graph $G$ of size $m_1\cdot m_2\cdots m_d$, we have $\gon(G)=|G|/\max_{i\le d}m_i$.''
Van Dobben de Bruyn and Gijswijt~\cite[Theorem~3.1 and Example~4.4]{vDdBG20} showed that treewidth is a lower bound on gonality and deduced the case of two-dimensional grids with more than one vertex. They credit the first proof in two dimensions to unpublished work of Derickx.
Aidun et al.~\cite[Theorem~5.2]{Aidun20} used treewidth for the grids $2\times2\times n$ with $n\ge3$. They also reported a brute-force calculation for $n=2$, and Aidun and Morrison~\cite[Theorem~18]{AidunMorrison20} proved that case by a burning argument.
Harp, Jackson, Jensen and Speeter~\cite[Theorem~1.1 and Propositions~5.3 and~5.4]{Harp22} introduced a stronger lower bound, the scramble number, which settles $2\times2\times n$ for all $n$ and the four-dimensional cube.
With it, Echavarria et al.~\cite[Corollaries~5.3, 5.4 and~5.9]{Echavarria22} proved the cases $\ell\times m\times n$ with $\ell\ge mn/2$, $2\times m\times n$ and $2\times2\times m\times n$, all sides at least~$2$.

For cubes, Cenek et al.~\cite[Theorems~3.6 and~3.7]{Cenek23} used the scramble number to settle dimension $5$ and showed that it is too small in every dimension from $6$ on.
Caleshu's unrefereed repository~\cite{Caleshu26} has a proof that the six-dimensional cube has gonality~$32$ and reports a computer-assisted lower bound of $56$ for the seven-dimensional cube.
A theorem of Dean, Everett and Morrison~\cite[Proposition~5.1]{Dean23} implies that $2^{d-1}$ is the least degree of a divisor of positive rank with values in $\{0,1\}$ on the $d$-dimensional cube. Their proof also burns one layer with few chips and inducts.
Our earlier paper~\cite{Graham26} proved the case of Theorem~\ref{thm:main} in which every side is~$2$.

We follow the plan of that paper, which uses one iteration of Dhar's burning algorithm (described in~\cite[Section~2]{Dean23}).
The chips stay where they are. A fire starts at one vertex and spreads to every vertex that has more burned neighbors than chips.
Fewer than $N/L$ edges cannot separate a grid into two parts with at least $N/4$ vertices each (Lemma~\ref{lem:iso}).
With fewer than $N/L$ chips, the burned set has fewer than $N/L$ boundary edges, so once a fire burns at least $N/4$ vertices, it burns more than $3N/4$.
Lemma~\ref{lem:burn} finds an empty vertex from which this happens, by induction.
But if a placement of fewer than $N/L$ chips had positive rank, we could move the chips so that a fire from any empty vertex burns fewer than half of the vertices, as we show in Section~\ref{sec:proof}.

For hypercubes, the induction passes to one layer, which is half of the cube.
In a grid, consider the layers across a side of length $m$ other than one fixed longest side. For one of these layers, the induction guarantees only that more than $3N/(4m)$ vertices burn, and for $m\ge4$ this bound is below the $N/4$ that Lemma~\ref{lem:iso} needs.
We therefore split the side as evenly as possible, which leaves at least a third of the vertices in each part.

For grids with equal sides, the statement about separating the grid is due to Bollob\'as and Leader~\cite{BL91} (see also Benjamini et al.~\cite[Corollary~2]{BEFKS16}).
It extends to unequal sides: if $K$ is a common multiple of the $m_i$, replace each vertex by a block with sides $K/m_1,\dots,K/m_d$. An edge in direction $i$ then becomes $m_iK^{d-1}/N\le LK^{d-1}/N$ edges of the grid with all sides $K$. There the theorem gives at least $K^{d-1}$ edges, hence at least $N/L$ in the original grid.
We give a direct proof instead.

\section{Idea of the proof}\label{sec:proof}

For $S\subseteq V$ let $\partial S$ be the set of edges with exactly one end in $S$.

\begin{lemma}\label{lem:iso}
Let $G$ be a grid with $N$ vertices and all sides at most $L$. For every $S\subseteq V$ we have $L\,|\partial S|\ge\min(4|S|,\,N,\,4(N-|S|))$.
In particular, if $L\,|\partial S|<N$, then $|S|<N/4$ or $|S|>3N/4$.
\end{lemma}

Let $\varphi(s)=\min(4s,1,4-4s)$. The claim is $L|\partial S|/N\ge\varphi(|S|/N)$.
We use induction on the dimension, with the same $L$, starting from a single vertex.
Cut $G$ into the $m\le L$ layers along one side, and let $a_i$ be the fraction of the $i$-th layer that lies in $S$. Let $a$, $p$ and $M$ be the mean, minimum and maximum of the $a_i$.
By induction, the edges inside the layers contribute at least $\frac1m\sum_i\varphi(a_i)$ to $L|\partial S|/N$.
Of the $N/m$ lines of $G$ across the layers, at least $(M-p)N/m$ meet a fullest layer in $S$ and an emptiest layer outside $S$. Each of them contains an edge of $\partial S$, and these edges contribute at least $(M-p)L/m\ge M-p$.
It remains to show that $\frac1m\sum_i\varphi(a_i)+M-p\ge\varphi(a)$, and we may assume $p<M$.

Since $\varphi$ is concave, the mean of the $\varphi(a_i)$ is at least the value at $a$ of the chord of $\varphi$ over $[p,M]$, so it is enough that $\varphi$ exceeds this chord by at most $M-p$.
If neither $\frac14$ nor $\frac34$ lies in $[p,M]$, then $\varphi$ is linear there and equals the chord.
Otherwise the gap is largest at $\frac14$ or $\frac34$, and by symmetry we may take $\frac14$.
Put $x=\frac14-p$ and $y=M-\frac14$, so that $x+y=M-p$ and $x\le\frac14$. The gap at $\frac14$ times $x+y$ is $4xy\le(x+y)^2$ if $y\le\frac12$, and otherwise it is
\[
  8xy-2x=(x+y)^2-(y-3x)^2-2x(1-4x)\le(x+y)^2 .
\]

Now let $c\colon V\to\Z_{\ge0}$ and $q\in V$. Put $c(v)$ chips on each vertex $v$ and start a fire at $q$.
The set $B_G(c,q)$ that burns in the end is the least set $U\ni q$ such that each $v\notin U$ has at most $c(v)$ neighbors in $U$. Hence $|\partial B_G(c,q)|\le\sum_v c(v)$.

\begin{lemma}\label{lem:burn}
Let $G$ be a grid with $N$ vertices and longest side $L$, and let $c\colon V\to\Z_{\ge0}$ satisfy $\sum_v c(v)<N/L$.
Then some $q$ with $c(q)=0$ has $|B_G(c,q)|>3N/4$.
\end{lemma}

Fix a side of length $L$ and induct on $N$. If all other sides are $1$, then $c=0$ and everything burns.
Otherwise split another side, of length at least $2$, as evenly as possible. Each part has at least $N/3$ vertices, and one of them, with $N'$ vertices, has fewer than $N'/L$ chips.
By induction, a fire from some empty $q$ burns more than $3N'/4\ge N/4$ vertices of this part. All of these also burn in $G$.
Since $B_G(c,q)$ has fewer than $N/L$ boundary edges and more than $N/4$ vertices, Lemma~\ref{lem:iso} shows that it has more than $3N/4$ vertices.

\medskip
\noindent\emph{Proof sketch of Theorem~\ref{thm:main}.}
For the upper bound, put one chip on each vertex of the first layer perpendicular to a longest side. For $i=1,\dots,L-1$ in turn, firing the union of the first $i$ layers moves the chips from layer $i$ to layer $i+1$.

For the lower bound we follow~\cite{Graham26}, with $N/L$ in place of the value $2^{d-1}$ for the $d$-dimensional cube.
A divisor of positive rank is equivalent to an effective one, which also has positive rank and has the same degree, since the values of $\Delta f$ sum to $0$.
So suppose that $D$ is effective, has positive rank and has degree less than $N/L$.

Let $D-\Delta f\ge0$ and $S=\{f\ge t\}$. The sum of $\Delta f$ over $S$ is the sum of $f(u)-f(w)$ over the edges $uw$ of $\partial S$ with $u\in S$, and it is at most $\deg D<N/L$.
Each term is at least $1$, so $S$ has fewer than $N/L$ boundary edges, and by Lemma~\ref{lem:iso} it has fewer than $N/4$ or more than $3N/4$ vertices.
Taking $t=f(u)$ also shows that $f$ changes by at most $\deg D$ along any edge.
Subtract from $f$ one of its median values. Then $f$ takes the value $0$, and $\{f>0\}$ and $\{f<0\}$ have at most $N/2$ vertices each, hence fewer than $N/4$. Call such an $f$ normalized.

The normalized functions are bounded, because each is $0$ somewhere and $G$ is connected.
If $f$ and $g$ are normalized, so is $h=\max(f,g)$. Indeed, $\Delta h\le\Delta f$ where $h=f$, and $\Delta h\le\Delta g$ where $h=g$, so $D-\Delta h\ge0$. Moreover, $\{h>0\}$ is the union of $\{f>0\}$ and $\{g>0\}$ and has fewer than $N/2$ vertices, and $\{h<0\}\subseteq\{f<0\}$ has fewer than $N/4$, so $h$ is $0$ somewhere.
Hence there is a greatest normalized function $F$. Let $D^*=D-\Delta F$.

Let $D^*(q)=0$. As $D$ has positive rank, some normalized $g\le F$ has $(D-\Delta g)(q)\ge1$. Let $U=\{g<F\}$, and let $v\notin U$ have $k$ neighbors in $U$. Then
\[
  0\le(D-\Delta g)(v)=D^*(v)+(\Delta(F-g))(v)\le D^*(v)-k .
\]
So $k\le D^*(v)$, and $q\in U$ because $(D-\Delta g)(q)>D^*(q)$. Therefore $B_G(D^*,q)\subseteq U$.
But $U\subseteq\{g<0\}\cup\{F>0\}$ has fewer than $N/2$ vertices. This holds for every $q$ with $D^*(q)=0$ and contradicts Lemma~\ref{lem:burn} with $c=D^*$.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} and Lemmas~\ref{lem:iso} and~\ref{lem:burn} are proved in Lean~4 with Mathlib, using the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The theorem, \texttt{Challenge.grid\_gonality}, reads
\begin{quote}\small\ttfamily
theorem grid\_gonality \{d : $\mathbb{N}$\} (hd : 0 < d) (m : Fin d $\to$ $\mathbb{N}$)\\
\hspace*{2em}(hm : $\forall$ i, 0 < m i) :\\
\hspace*{1em}gonality (grid m) = ($\prod$ i, m i) / univ.sup m
\end{quote}
Here \texttt{grid m} is the graph on $\prod_i\{0,\dots,m_i-1\}$ with adjacency as in Section~\ref{sec:intro}. The number \texttt{univ.sup m} is $\max_i m_i$; it divides the product, so the division is exact.
The definition of \texttt{gonality} is the one in Section~\ref{sec:intro}, with all integer-valued divisors allowed. In Lean the minimum is over natural numbers, which loses nothing because a divisor of positive rank has positive degree.
The hypotheses \texttt{hd} and \texttt{hm} say that $d\ge1$ and that every side is at least $1$, so the theorem covers every grid in the conjecture.
The theorem \texttt{Challenge.grid\_gonality\_explicit} adds that the minimum is attained by a divisor with values in $\{0,1\}$.
Section~\ref{sec:intro} cites the fact that two effective divisors are equivalent exactly when moves lead from one to the other. This fact is not part of the Lean proof.
The code is available at~\cite{Code}.


\begin{thebibliography}{13}
\footnotesize\raggedright
\setlength{\itemsep}{0.5pt}

\bibitem{Aidun20}
I.~Aidun, F.~Dean, R.~Morrison, T.~Yu, and J.~Yuan,
\emph{Treewidth and gonality of glued grid graphs},
Discrete Appl. Math. \textbf{279} (2020), 1--11,
\url{https://doi.org/10.1016/j.dam.2019.10.024}; arXiv:1808.09475.

\bibitem{AidunMorrison20}
I.~Aidun and R.~Morrison,
\emph{On the gonality of Cartesian products of graphs},
Electron. J. Combin. \textbf{27} (2020), no.~4, Paper~P4.52,
\url{https://doi.org/10.37236/9307}; arXiv:1909.10421.

\bibitem{BEFKS16}
I.~Benjamini, D.~Ellis, E.~Friedgut, N.~Keller, and A.~Sen,
\emph{Juntas in the $\ell^1$-grid and Lipschitz maps between discrete tori},
Random Structures Algorithms \textbf{49} (2016), no.~2, 253--279,
\url{https://doi.org/10.1002/rsa.20623}; arXiv:1311.6958.

\bibitem{BL91}
B.~Bollob\'as and I.~Leader,
\emph{Edge-isoperimetric inequalities in the grid},
Combinatorica \textbf{11} (1991), no.~4, 299--314,
\url{https://doi.org/10.1007/BF01275667}.

\bibitem{Caleshu26}
Caleshu,
\emph{math-conjectures} (unrefereed repository):
\href{https://github.com/Caleshu/math-conjectures/blob/59cdccc66a2b021f4e1de295b293583abe95a2a9/Conjectures/GonalityQ6/SIGNED_CUBE_PROOF.md}{\emph{A proof of $\operatorname{gon}(Q_6)=32$ using Huang's signed cube}}, December~7, 2026;
\href{https://github.com/Caleshu/math-conjectures/blob/932f01d574cc828dba2ddb9fff29e984db6c4b3a/ResearchNotes/HypercubeGonalityQ7LowerBound56.md}{\emph{The seven-cube has divisorial gonality at least $56$}}.

\bibitem{Cenek23}
L.~Cenek, L.~Ferguson, E.~Gebre, C.~Marcussen, J.~Meintjes, R.~Morrison, L.~Ostermeyer, and S.~Ramakrishna,
\emph{Uniform scrambles on graphs},
Australas. J. Combin. \textbf{87} (2023), no.~1, 129--147; arXiv:2108.09821.

\bibitem{Dean23}
F.~Dean, M.~Everett, and R.~Morrison,
\emph{Multiplicity-free gonality on graphs},
Electron. J. Graph Theory Appl. \textbf{11} (2023), no.~2, 357--380,
\url{https://doi.org/10.5614/ejgta.2023.11.2.2}; arXiv:2107.12955.

\bibitem{vDdB12}
J.~van Dobben de Bruyn,
\emph{Reduced divisors and gonality in finite graphs},
Bachelor's thesis, Universiteit Leiden, August~8, 2012,
\url{https://web.archive.org/web/2020id_/https://www.math.leidenuniv.nl/scripties/BachvanDobbendeBruyn.pdf}.

\bibitem{vDdBG20}
J.~van Dobben de Bruyn and D.~Gijswijt,
\emph{Treewidth is a lower bound on graph gonality},
Algebr. Comb. \textbf{3} (2020), no.~4, 941--953,
\url{https://doi.org/10.5802/alco.124}; arXiv:1407.7055.

\bibitem{Echavarria22}
M.~Echavarria, M.~Everett, R.~Huang, L.~Jacoby, R.~Morrison, and B.~Weber,
\emph{On the scramble number of graphs},
Discrete Appl. Math. \textbf{310} (2022), 43--59,
\url{https://doi.org/10.1016/j.dam.2021.12.009}; arXiv:2103.15253v3.

\bibitem{Graham26}
P.~Graham,
\emph{Divisorial gonality of the hypercube},
Zenodo, December~2026,
\url{https://doi.org/10.5281/zenodo.25612772}.

\bibitem{Code}
P.~Graham,
\emph{Divisorial gonality of grids} (Lean~4 formalization),
2026,
\href{https://github.com/6/clank-lab/tree/grid-gonality-v1/results/grid-gonality}{code}.

\bibitem{Harp22}
M.~Harp, E.~Jackson, D.~Jensen, and N.~Speeter,
\emph{A new lower bound on graph gonality},
Discrete Appl. Math. \textbf{309} (2022), 172--179,
\url{https://doi.org/10.1016/j.dam.2021.11.003}; arXiv:2006.01020.

\end{thebibliography}
\end{document}